\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\proofloc}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\newcommand{\place}[1]{\phantomsection\label{#1}}
\newcommand{\currentheading}{}
\newtheorem*{statement}{\currentheading}
\newcommand{\startresult}[1]{\renewcommand{\currentheading}{#1}\begin{statement}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\smallheading}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\entry}[3]{\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\if\relax\detokenize{#2}\relax\else\hyperref[#1]{#2}\fi}\hyperref[#1]{#3}\nobreak\leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\hspace{.4em}\pageref{#1}\par}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\secx}[3]{\Needspace{7\baselineskip}\section*{#1.\texorpdfstring{\enspace}{ }#2}\label{#3}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp simultaneous guarantees for unknown dependence and future utilities}}
\title[Unknown dependence and future utilities]{Sharp simultaneous guarantees for unknown dependence and future utilities}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{December 2026}
\usepackage{tikz}
\definecolor{inkfig}{HTML}{14374E}
\definecolor{gainfig}{HTML}{037B77}
\definecolor{cutfig}{HTML}{AD4C25}
\hypersetup{pdftitle={Sharp simultaneous guarantees for unknown dependence and future utilities},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Several specialists choose different dependence laws on the same observations. We ask what one law can guarantee before the utility is specified. We reduce the worst possible loss over all finite observation spaces, all joint scores of a prescribed order width and all increasing utilities to an optimization on one scalar price distribution. We obtain the same sharp comparison without an outcome order on Polish spaces under a finite averaging condition. A finite calculation has an error independent of alphabet size, even for discontinuous requests. For threshold requests we obtain an exact test by splitting positive integers and a closed form for two operating levels. For a single ordered score the worst additive regret equals \(1/e\) precisely from six inputs onward. For two inputs it is \(1/3\). The same guarantees govern decisions under submodular capacities with integral resource requirements. Allowing real requirements of at least one per use moves the transition from six units to three. Restricting the price laws to decreasing densities gives a false universal guarantee, even for smooth approximations of a two-level request.
\end{abstract}
\maketitle

\Needspace{7\baselineskip}\section*{Contents}
{\small\setlength{\parindent}{0pt}
\entry{main}{1}{The decision problem and its scalar equivalent}
\entry{menu}{2}{A finite calculation for every later utility}
\entry{threshold}{3}{Thresholds and a linear program on prices}
\entry{two}{4}{Two operating levels and the role of connected components}
\entry{negative}{5}{Why decreasing densities miss a conflict}
\entry{phase}{6}{When the general regret bound becomes sharp}
\entry{bounded}{7}{Small certificates and conditional information}
\entry{divisible}{8}{A change of regime for real resource requirements}
\entry{realgrid}{9}{Finite optimization for continuously varying use}
\entry{profiles}{10}{Arbitrary families of joint payoffs}
\entry{question}{}{Open question}
\entry{references}{}{References}}
\Needspace{12\baselineskip}\section*{Table of results}
\begingroup\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\noindent\begin{tabularx}{\linewidth}{@{}L{.235\linewidth}>{\raggedright\arraybackslash}X L{.22\linewidth}@{}}
\toprule Hypotheses & Conclusion & Statement and proof\\ \midrule
All increasing utilities & One scalar law and a budget on functions give the exact worst shortfall at every width. & \hyperref[A]{Theorem A}\newline\proofloc{Ap}{Proof}\\
Unordered payoffs on Polish spaces & The same sharp comparison holds under a local averaging condition. It includes nonlinear matrix measurements. & \hyperref[J]{Theorem J}\newline\proofloc{Jp}{Proof}\\
Grid of resolution \(T\) & A finite optimization gives two-sided error \(1/(wT)\), even for jumps in the demand. & \hyperref[B]{Theorem B}\newline\proofloc{Bp}{Proof}\\
Upper events & Integer splitting gives a complete test. A concave piecewise linear demand gives one linear program at each resolution. & \hyperref[C]{Theorem C}\newline\proofloc{Cp}{Proof}\\
Two nested events & A sequence of rational breakpoints gives the full region of simultaneous guarantees. & \hyperref[D]{Theorem D}\newline\proofloc{Dp}{Proof}\\
Decreasing densities & A two-point law violates demands passing every test in this smaller class. & \hyperref[E]{Theorem E}\newline\proofloc{Ep}{Proof}\\
Power demands & Sharp transition in the number of inputs. Exact two-input additive regret at every width. & \hyperref[F]{Theorem F}\newline\proofloc{Fp}{Proof}\\
Short certificates & The effective number of inputs is the number needed to force a crossing. & \hyperref[G]{Theorem G}\newline\proofloc{Gp}{Proof}\\
Real resource use & The sharp transition for additive regret on a chain moves from six to three. & \hyperref[H]{Theorem H}\newline\proofloc{Hp}{Proof}\\
Continuous choices of use & Rounding whole requests gives finite tests independent of the number of resources. & \hyperref[I]{Theorem I}\newline\proofloc{Ip}{Proof}\\
\bottomrule\end{tabularx}\endgroup
\section*{Introduction}
An input can be a complete record with arbitrary internal dependence. The individual input laws are prescribed but their coupling is free. An outcome may record errors, a price, the quality after an optimization, or a whole partially ordered vector of measurements. A specialist knows which utility of this outcome will matter. A common policy must choose its coupling earlier.

Two freedoms make these problems large. The number of possible joint observations multiplies with the number of inputs. The number of future utilities need not be finite even on a fixed table. We eliminate the original observation spaces from the worst-case question. In the threshold problem the remaining competitors divide integer prices among a bounded number of occurrences. Every strict violation has a finite realization with scalar prices and a choice of chain. The final section also allows families of payoffs that need share no outcome order.

\secx{1}{The decision problem and its scalar equivalent}{main}
Let \(r\ge2\) be the number of inputs. Unless specified otherwise the spaces are finite and increasing means nondecreasing. For marginals \(\mu_i\) write \(\Pi\) for their unrestricted coupling polytope. Let \(Z\) be any map from the product into a finite order of width at most \(w\), the largest size of a set of pairwise incomparable points. For an increasing function \(f\) into \([0,1]\), put
\[
               H(f)=\max_{\pi\in\Pi}\E_\pi f(Z).
\]
Given a nondecreasing \(B:[0,1]\to[0,1]\) with \(B(0)=0\), define the universal shortfall
\[
 R_{r,w}(B)=
 \sup_{\mu_i,Z}\ \min_{\pi\in\Pi}\ \sup_f
                \big\{B(H(f))-\E_\pi f(Z)\big\}.                   \tag{1}
\]
All possible finite alphabets and orders of the stated width are included. Write \(R^0_{r,w}\) for the same problem with indicators of upper sets as the requests. Taking \(B(p)=p\) gives ordinary additive regret. Taking \(B(p)=\lambda p\) and asking for zero shortfall tests a common approximation fraction. A jump in \(B\) at a specified probability tests a service requirement.

For a scalar finitely supported law \(\mu\) on \([0,1]\), denote the sum of \(r\) variables of that law by \(S\). Write
\[
  L_\mu(g)=\max_{\gamma\in\Pi(\mu,\ldots,\mu)}
                      \E_\gamma g(\min(1,S)).
\]
A menu consists of finitely many increasing \(g_j:[0,1]\to[0,1]\) with probability weights \(\lambda_j\). Its restriction is
\[
                 \sum_j\lambda_j g_j(t)\le t\qquad(0\le t\le1).  \tag{2}
\]

\place{A}\startresult{Theorem A}
For every \(r,w,B\) as above,
\[
 \boxed{\displaystyle
 R_{r,w}(B)=\sup_{\mu,\{\lambda_j,g_j\}}
  \left\{\sum_j\lambda_j B(L_\mu(g_j))
                    -\frac r w\int x\,d\mu(x)\right\}.}            \tag{3}
\]
For \(R^0\) use only increasing indicators in (2), allowing zero. In fact, with \(H_\mu(t)=\sup_\gamma\gamma(S>t)\),
\[
 R^0_{r,w}(B)=\sup_\mu
       \left\{\int_0^1 B(H_\mu(t))\,dt-\frac r w\int x\,d\mu(x)\right\}.  \tag{4}
\]
When \(B\) is convex, \(R=R^0\).
\end{statement}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.05cm,y=2.28cm,font=\small]
\foreach \a in {0,1.55}{
\begin{scope}[shift={(\a,0)}]
\draw[->,inkfig] (0,0)--(0,1.16);
\draw[->,inkfig] (0,0)--(1.1,0);
\node[below left] at (0,0){$0$};
\node[below] at (1,0){$1$};
\end{scope}}
\fill[gainfig!20] (0,0)--(0,.66667)--(.66667,0)--cycle;
\draw[very thick,gainfig] (0,.66667)--(.66667,0)--(1,0);
\node[left] at (0,.66667){$2/3$};
\node[below] at (.66667,0){$2/3$};
\node[gainfig] at (.56,.85){$Q(s)$};
\node at (.19,.22){$2/9$};
\node[right] at (1.1,0){$s$};
\begin{scope}[shift={(1.55,0)}]
\fill[inkfig!13] (0,0)--(0,1)--(.33333,1)--(1,.33333)--(1,0)--cycle;
\draw[very thick,inkfig] (0,1)--(.33333,1)--(1,.33333);
\draw[dashed,cutfig] (.33333,1)--(.33333,0) node[below]{$1/3$};
\node[inkfig] at (.83,1.03){$\min(1,4/3-p)$};
\node[left] at (0,1){$1$};
\node at (.56,.4){$7/9$};
\node[right] at (1.1,0){$p$};
\end{scope}
\end{tikzpicture}
\caption{Two records with $w=1$ and $B(p)=p$. On the left is the decreasing price quantile. To cover mass $p$, pair ranks $s$ and $p-s$ on $[0,p]$. The best capped level on the right uses a different pairing for each $p$. Its area less twice the price integral is $7/9-4/9=1/3$. Section 6 proves sharpness.}
\end{figure}

The dimension of the records and the number of possible original outcomes have disappeared. Width enters (3) only through the price of the common scalar law. The coupling optimizing \(L_\mu(g_j)\) may depend on \(j\). This freedom is exactly what the coupling in (1) must compete with.

\smallheading{Earlier comparisons.}
In the author's earlier work on threshold policies, a general feasible family can be tested by a single first-moment budget. A hard binary quota realizes the general obstruction. In particular the unrestricted additive bound at width \(w\) is \(e^{-1/w}\). With fixed marginals and no hard joint restrictions, a scalar sum test for attainability on a chain appeared in the author's preceding work on simultaneous thresholds. Theorem A retains the full shortfall and all increasing utilities for this latter information model. Sections 2--6 give procedures and exact distinctions for this model. We give the arguments in full. The only one-probability extremal input used below is the reduced convolution theorem of Blanchet, Lam, Liu and Wang~\cite[Proposition 2]{BLLW}.

\place{Ap}\begin{proof}[Proof of Theorem A]
For a finite list of requests \(f_j\), minimax on the finite coupling polytope gives the best common shortfall as
\[
 \max_{\lambda\in\Delta}\left\{
       \sum_j\lambda_j B(H(f_j))-\max_{\pi\in\Pi}\E_\pi V(Z)\right\},
 \qquad V=\sum_j\lambda_j f_j .                                    \tag{5}
\]
This remains valid with a supremum over finite lists and mixtures for an arbitrary request set. Indeed the individual feasibility conditions at a proposed shortfall are closed half-spaces in the compact polytope. This argument uses no continuity of \(B\).

Finite transport duality for the last maximum gives prices \(v_i(x_i)\) with
\[
 V(Z(x))\le\sum_i v_i(x_i),\qquad
 \sum_i\E_{\mu_i} v_i=\max_{\pi\in\Pi}\E_\pi V(Z).                   \tag{6}
\]
We may take them nonnegative. Their minima sum to a nonnegative number by evaluating at the tuple of minimizers. Subtract the individual minima and add their sum to one price.

Use the scalar law obtained by mixing the \(r\) laws of \(\min(1,w v_i(X_i))\) equally. In any joint experiment these prices become identically distributed by a uniform random permutation. Below \(t=1\) define
\[
 g_j(t)=\max\{ f_j(z): w V(z)\le t\},
\]
using zero for the empty maximum. Put \(g_j(1)=\max_z f_j(z)\). For \(t<1\), partition the outcome order into at most \(w\) chains by Dilworth's theorem~\cite{Dil}. On each chain with a qualifying element, the largest such element maximizes every request on the qualifying part of the chain. Bounding a maximum by the sum of these nonnegative values proves (2). At \(t=1\) it follows from boundedness. Now \(f_j(Z(x))\le g_j(\min(1,S))\) for the permuted prices, by (6), even when a price was clipped. Since the scalar cost in (3) is at most the price in (6), this proves the upper bound.

For the reverse inequality append an independent uniform residue modulo \(w\) to each scalar marginal. The sum of the residues selects one of \(w\) disjoint chains. On the selected chain record \(\min(1,S)\), which has finitely many possible values. Take copies of the requests \(g_j\) supported on individual chains and zero off their chain, with weights \(\lambda_j/w\) per chain. Each specialist can force its own chain by choosing \(r-1\) independent uniform residues and completing the required sum. These residues may be taken independently of any prescribed scalar coupling. Thus its optimum is \(L_\mu(g_j)\). The weighted payment of any single law is at most \(\E S/w\) by (2). This proves the opposite bound, also for indicators.

A weighted list of increasing indicators satisfying (2) specifies a random threshold whose probability of falling at or below \(t\) is at most \(t\). On the finite set of possible capped values one can use the first value at which the indicator turns on, assigning the zero function threshold infinity. For any decreasing reward on thresholds the largest integral under this condition is obtained by rounding a uniform threshold upward to the next available value, with overflow assigned to infinity. This proves (4), independently of endpoint conventions at finitely many jumps.

Finally for convex \(B\), integrate the level indicators of \(f\). Its specialist value is at most the integral of the specialist level values. Monotonicity and Jensen's inequality transfer the same additive shortfall from the levels to \(f\).
\end{proof}

\secx{2}{A finite calculation for every later utility}{menu}
Write \(E_T=\{0,1/T,\ldots,1\}\). In (3) restrict both the scalar support and all input and output values of the menu functions to \(E_T\), testing functions on this grid only. Replace (2) on the grid by
\[
                 \sum_j\lambda_j g_j(t)\le t+1/T .                \tag{7}
\]
Call the resulting supremum \(W_T\).

\place{B}\startresult{Theorem B}
For every allowed \(B\),
\[
                 W_T-1/(wT)\ \le R_{r,w}(B)\le W_T+1/(wT).         \tag{8}
\]
Only \(T+2\) menu functions need positive weight. For continuous piecewise linear \(B\) with rational breakpoints and values, \(W_T\) is the largest of finitely many rational linear program values. The size has no dependence on the original alphabet or the number of requests.
\end{statement}

\place{Bp}\begin{proof}
The left inequality follows by the residue construction in the proof of Theorem A, using (7). For the right inequality take any finite scalar law and menu in (3). We need a grid marginal usable in a different coupling for each request.

Given \(x\) put \(y=\min(1,x+1/(rT))\). Randomly round \(Ty\) to its adjacent integers with its mean preserved, then divide by \(T\). This gives a new scalar law costing at most \(1/(wT)\) more in (3). On any tuple, the rounding coins can be coupled to round the sum to one of the two nearest integers as well. For a direct construction lay out intervals of lengths equal to the fractional parts, end to end. Count the points of a uniformly shifted integer lattice in each interval. Each count is zero or one with the required mean and the total has the asserted property.

If any \(y_i=1\), the rounded sum is at least one. Otherwise the increase of the sum in grid units was one before rounding, so rounding down even the full sum still dominates the old sum. The capped sum therefore increases weakly in a coupling of the old and new tuples. Every individual rounded marginal depends only on its original marginal. Round the output \(g_j\) upward on the grid. The new functions satisfy (7), and every specialist payment increases weakly. This proves (8) even at discontinuities of \(B\).

There are finitely many nondecreasing grid functions. At fixed scalar law maximize over their weights. The simplex constraint and the \(T+1\) inequalities give the support bound by a basic optimal solution. Enumerate vertices of this same weight polytope before optimizing the scalar law. For each vertex introduce a common probability vector on the grid and a separate law on grid words per active function, with all its marginals equal to that probability vector. Its payoff is linear in the word masses. Monotonicity permits optimization over the actual payments, since every function can use a separate maximizing law. Restrict each payment to one of the linearity intervals of \(B\) and enumerate the choices. This proves the rational assertion. For a fixed function its word variables may equally be flows on \(r\) successive additions with sums capped at \(T\), using the marginal frequencies at every step. The passage from flows to laws is path decomposition. Enumeration of the menu can be costly. Section 3 removes this enumeration for the threshold problem.
\end{proof}

\secx{3}{Thresholds and a linear program on prices}{threshold}
For each \(j=1,\ldots,T\) split \(j\) into \(r\) nonnegative integers \(d_1,\ldots,d_r\). Order is immaterial. A split uses
\[
                   N_h(d)=\#\{i:d_i\ge h\}
\]
units of the resource indexed by \(h\). Give the splits nonnegative masses \(x_{j,d}\). The same capacities \(z_h\) are available afresh for every \(j\). Impose
\[
 \begin{gathered}
       r\ge z_1\ge\cdots\ge z_T\ge0,\qquad
       p_j=\sum_{d:\,\sum d_i=j}x_{j,d}\le1,\\
       \sum_d x_{j,d} N_h(d)\le z_h
                      \qquad(1\le h,j\le T).                     \tag{9}
 \end{gathered}
\]
Define
\[
 D_T=\frac1T\sup\left\{\sum_{j=1}^T B(p_j)
                  -\frac1w\sum_{h=1}^T z_h:\ \textup{(9) holds}\right\}.
\]
The zero solution gives \(D_T\ge0\).

\place{C}\startresult{Theorem C}
For every \(r,w,B\) as in Theorem A,
\[
                  D_T\le R^0_{r,w}(B)\le D_T+\frac1{wT}.           \tag{10}
\]
Thus a common law paying \(B(H(f))\) on every increasing indicator exists in every instance if and only if \(D_T=0\) for every integer \(T\). Each strict violation gives an instance with at most \(w(T+1)\) symbols per input. For concave continuous piecewise linear \(B\) this is a single linear program per resolution with \(O(rT^3)\) flow variables.
\end{statement}

\place{Cp}\begin{proof}
First restrict (4) to \(\mu\) supported on \(E_T\). Put \(z_h=r\mu([h/T,1])\). Its price is \(\sum_h z_h/(wT)\). At level \(j\) take an optimizing law and keep the tuples with sum at least \(j/T\). In grid units decrease entries on each retained tuple until the sum is \(j\). This gives (9) with \(p_j\) equal to the optimal success probability.

Conversely any admissible \(z\) specifies the grid marginal by its upper tails \(z_h/r\). Permute each split uniformly, mixing with its specified mass, and put the remaining mass at the zero tuple. The marginal at each position is stochastically below the specified one by (9). Couple each coordinate upward to its prescribed law. For example take a uniform rank in the quantile interval of its old value and use this rank in the new quantile function. No successful tuple is lost. Since the thresholds with \(S>t\) in the \(j\)th open grid interval amount to \(S\ge j/T\), the restricted value is precisely \(D_T\). The lower construction of Theorem A uses a single residue for each input in addition to the price symbol.

The coupled rounding of Section 2 increases the capped sum for every specialist and adds at most \(1/(wT)\) to the cost. No rounding of the threshold functions is needed. This proves (10).

For the flow formulation use \(r\) layers of steps, going from total zero to total \(j\). A step of size \(d_i\) uses one unit in each row \(1\le h\le d_i\). Flow decomposition proves equivalence to (9). There are \(O(rj^2)\) arcs for \(j\). For a concave piecewise linear demand bound the reward variable above by every supporting affine piece at \(p_j\). The resulting linear program has the stated value. With arbitrary continuous piecewise linear demands one may instead enumerate the intervals containing the \(p_j\)'s.
\end{proof}

The criterion charges the number of inputs and the accuracy. There is no optimization over an unspecified marginal distribution or over a coupling oracle left at a fixed resolution. For rational input data and concave piecewise linear demand it yields an additive approximation in time polynomial in \(r,T\) and the bit length of the demand and width. An exact zero assertion involves all resolutions.

\secx{4}{Two operating levels and the role of connected components}{two}
Consider nested events \(A\subseteq D\) on a table with \(r\) prescribed marginals. Suppose some coupling puts mass at least \(p\) on \(A\) and a possibly different one puts mass at least \(q\) on \(D\), where \(0<p\le q\le1\). We want the full set of pairs \(x,y\in[0,1]\) universally attainable on \(A,D\) by one coupling.

For \(T\ge U\ge0\), define a function \(\ell(s)=\ell_r(s;T,U)\) on \(s\ge0\). Start with \(\max(T,sU)\) on \([0,r-1]\) and at the nodes
\[
                    s_j=r-1+\frac1j,\qquad j=1,2,\ldots .         \tag{11}
\]
Use linear interpolation from \(s_{j+1}\) to \(s_j\), and set \(\ell(s)=\ell(r)+(s-r)U\) for \(s\ge r\). This function is convex with slopes in \([0,U]\). The nodes in (11) are needed even when the coupling itself can split probabilities arbitrarily.

\place{D}\startresult{Theorem D}
The full region is given by
\[
       (T-U)x+Uy\ \le\ p\,\ell_r(q/p;T,U)
                       \qquad(T\ge U\ge0).                       \tag{12}
\]
At fixed \(p,q\) finitely many tests suffice. In addition to the endpoints \(U=0\) and \(T=U\), take the breakpoints in \(T/U\) of the right side. The largest fraction guaranteed simultaneously for two levels, uniformly in \(p,q\), is \(r/(2r-1)\).
\end{statement}

\smallheading{Example.}
With three inputs and \(q/p=11/4\), the ratio lies halfway between \(5/2\) and \(3\). At \(T=11/4,\ U=1\) the right side of (12) is \(23p/8\), strictly greater than the bound \(11p/4\) obtained by considering the two specialists separately.

\place{Dp}\begin{proof}
The downward closure of attainable pairs is convex and closed. Its supporting function in a nonnegative direction is the maximum expected value of
\[
                    W=(T-U)\ind_A+U\ind_D .
\]
Hence we must minimize this maximum over all allowed tables. Take a nonnegative marginal price cover of \(W\) realizing the maximum, as in (6). From the specialists select successful sublaws of masses \(p,q\), respectively.

First take rational marginal and sublaw masses, and multiply by a common denominator \(N\). Each marginal atom now has an integer number of copies, each bearing its original price. In each of the two lists of successful tuples assign a separate copy to each use of that atom. A copy may occur once in each list. Form a bipartite multigraph on the two lists by joining tuples when they share a copy, once per shared copy. Its maximum degree is at most \(r\).

In a component with \(a>0\) first-list tuples and \(b\) second-list tuples the sum of prices of distinct copies is at least \(\max(aT,bU)\). Connectivity implies
\[
                   a+b-1\le ra,\qquad b\le(r-1)a+1 .
\]
Since \(a,b\) are integers, \(b/a\) is at most \(r-1\) or is exactly \(s_a\). In either case the cost is at least \(a\ell(b/a)\). An isolated second-list tuple costs at least \(U\). Apply Jensen's inequality with weights proportional to \(a\), then use the bound \(U\) on the slopes to include the isolated second-list tuples. The total price divided by \(N\) is at least \(p\ell(q/p)\). The same bound holds for real data. The two sublaws and the marginal masses lie in a rational polytope given by marginal dominance, normalization and nonnegativity. Approximate them jointly by rational points with masses tending to \(p,q\), keeping the same feasible price cover, and pass to the limit.

We construct tables attaining the bound. The point of the construction is to meet both degree bounds at the price predicted by the component count. First take a rational ratio \(s=b/a\) in \([1,r-1]\), or a node \(s=s_j\) with \(a=j\). Divide \([0,b]\) in two ways, into \(a\) intervals of length \(s\) and into \(b\) unit intervals. Give each intersection of positive length one price equal to its length times \(\max(T/s,U)\). Each long interval meets at most \(r\) units. At the nodes this uses the fact that each left endpoint has fractional part at most \(1-1/j\). Each unit interval meets at most two long intervals. Pad each interval's list of prices to length \(r\) by zeros. The long lists have sum at least \(T\), the unit lists sum at least \(U\), and the inventory of intersection prices has total \(a\ell(s)\).

Give every list and every intersection in this construction the same probability weight. For a ratio between adjacent nodes, mix their constructions in proportions by first-list mass to get total first-list mass \(p\) and second-list mass \(q\). For ratios in \([1,r-1]\) use two rational ratios in the same affine segment whenever possible. If the desired ratio itself is an irrational corner \(T/U\), take rational ratios on either side approaching the corner. This gives arbitrarily close prices, sufficient for the infimum. Beyond \(r\) add isolated second-list tuples with price \(U\) in one slot. In all cases the inventory of positive prices has mass at most \(rq\) because every such price occurs in a second-list tuple.

Normalize that inventory by \(r\) and pad by mass at zero to obtain a common scalar probability law. Both lists separately realize their successes for this law after permutation, padding failures and lifting marginals as in Section 3. Use the events that the scalar sum is at least \(T\) and at least \(U\), respectively. Their weighted payment \(W\) is bounded by the sum itself, whose mean is the inventory cost. This proves (12), with an infimum sufficient at every boundary. The finite test follows by homogeneity and linearity between breakpoints.

Finally for \(1\le s\le r\),
\[
 \frac{T+(s-1)U}{\ell(s)}
 \le \frac{T+(s-1)U}{\max(T,sU)}
 \le 2-\frac1s\le2-\frac1r
\]
for nonzero weights. Past \(r\) numerator and denominator grow at the same rate. Equality is forced at \(q=rp\) by Bernoulli marginals of success probability \(p\le1/r\). Take \(A\) to be all successes, \(D\) any success. The specialist values are \(p,rp\) and \((r-1)\ind_A+\ind_D\) never exceeds the number of successes.
\end{proof}

\secx{5}{Why decreasing densities miss a conflict}{negative}
A natural way of simplifying (4) is to test only scalar laws with decreasing densities. Their quantile optimization has a sharp convolution formula. Does this give the same zero-shortfall test? The following answers the question left open in the author's earlier work on one coupling for all thresholds.

\place{E}\startresult{Theorem E}
For every \(r\ge2\) there is a smooth nondecreasing \(B\), with \(B(0)=0\), for which
\[
          \int_0^1 B(H_\mu(t))\,dt\le r\int x\,d\mu(x)             \tag{13}
\]
holds for every nonnegative law with a convex decreasing upper quantile, but fails for a two-point law on \([0,1]\). This includes in the passing class every law with decreasing density on an interval starting at its lower endpoint.
\end{statement}

\place{Ep}\begin{proof}
Take \(p=1/(2r),\ \lambda=1/(2r)\), and put
\[
 d=\frac{\lambda^2}{1+2\lambda},\qquad
 u=(1-\varepsilon)p,\qquad A=\frac{u}{1+d}.
\]
Here \(\varepsilon>0\) will be sufficiently small. Let \(B\) rise from zero to \(A\) on \([u,p]\), and from \(A\) to \(A(1+\lambda)\) on \([ru,rp]\), remaining constant elsewhere. Smooth monotone steps flat at their ends suffice.

Let \(Q\) be the decreasing upper quantile and \(m=\int_0^1 Q\). The length of the set of positive thresholds with \(H_\mu(t)>u\) is at most \(r\int_0^uQ/u\), by retaining a sublaw of mass \(u\) and bounding its mean. For \(H_\mu(t)>ru\) the length is at most \(rQ(u)\), by the union bound. Thus the left side of (13) is at most
\[
            \frac{rA}{u}\left(\int_0^u Q+\lambda uQ(u)\right).
\]
For decreasing convex \(Q\) the parenthesis is at most \((1+d)m\). We can assume a finite mean. It suffices to check constants and the ramps \(Q(s)=(b-s)_+\), \(0<b\le1\), by integrating the nonnegative second derivative measure and including the terminal slope, or by polygonal approximation. Constants give \(u(1+\lambda)\le1\). Ramps with \(b\le u\) give equality with \(m\). For \(b>u\), divide by \(m=b^2/2\) and write \(v=1-u/b\). The result is
\[
                  1+2\lambda v-(1+2\lambda)v^2\le1+d .
\]
This proves (13) for the stated class.

Now put mass \(p\) at \(1/r\) and the rest at zero. Disjoint successes give probability \(rp\) up to \(1/r\), and coincident successes give probability \(p\) up to one, with endpoints immaterial. Consequently the integral is at least \(A(1+\lambda/r)\), strictly larger than the cost \(p\) for small \(\varepsilon\), since \(d<\lambda/r\). If the test uses the whole positive half-line, the same proof applies. In particular the counterexample is independent of any truncation convention.
\end{proof}

\secx{6}{When the general regret bound becomes sharp}{phase}
There is a simple upper bound which forgets how a scalar total splits into \(r\) prices. The question is when splitting preserves the bound at \emph{all} active levels. For a continuous demand define
\[
 J_B(m)=m B(1)+m\int_m^1\frac{B(u)}{u^2}\,du-\frac m w
                   \quad(0<m\le1),\qquad J_B(0)=0.              \tag{14}
\]
The value at zero is continuous by \(B(0)=0\). Write \(J^*=\max_{[0,1]} J_B\).

\place{F}\startresult{Theorem F}
For continuous strictly increasing \(B\) and \(J^*>0\),
\[
 R^0_{r,w}(B)\le J^*,\qquad
 R^0_{r,w}(B)=J^*\quad\Longleftrightarrow\quad
       \text{some maximizer of \(J_B\) is at least \(2/r\)}.       \tag{15}
\]
If \(J^*=0\), the shortfall is zero. For \(B(p)=p^\theta,\ \theta>0\), the unique maximizer and value are
\[
 m_*=\begin{cases}
       \big(1-(\theta-1)/(\theta w)\big)^{1/(\theta-1)}&\theta\ne1,\\
       e^{-1/w}&\theta=1 ,
      \end{cases}
 \qquad J^*=m_*^\theta .                                         \tag{16}
\]
For convex \(B\) these statements hold for all increasing utilities. In particular
\[
 \begin{aligned}
 R_{r,w}(\mathrm{id})&\le e^{-1/w},&
 R_{r,w}(\mathrm{id})=e^{-1/w}
       &\quad\Longleftrightarrow\quad r\ge 2e^{1/w},\\
 R_{2,w}(\mathrm{id})&=\frac{2w-1}{2w+1}.&&                       \end{aligned}\tag{17}
\]
\end{statement}

At width one the first integer attaining the general additive bound is six. At width two it is four. At every larger finite width it is three. These values are suprema over finite instances with prescribed marginals and freedom to couple them. A joint quota can change the answer even for two inputs.

\place{Fp}\begin{proof}
\emph{Upper bound.}
In (4) put \(m=r\int x\,d\mu(x)\). For all couplings \(H_\mu(t)\le\min(1,m/t)\), by Markov's inequality. For \(m\le1\) its substitution gives (14). For \(m>1\) the bound is at most \(J_B(1)\). For a power demand the derivative on the open interval is
\[
 J_B'(m)=\frac{\theta(1-m^{\theta-1})}{\theta-1}-\frac1w
           \quad(\theta\ne1),\qquad
 J_{\mathrm{id}}'(m)=-\log m-\frac1w .
\]
It is strictly decreasing and changes sign once, giving (16).

\smallskip\noindent\emph{Attainment above the transition.}
Fix \(m\in[2/r,1]\) and take the upper quantile
\[
                    Q(s)=m(1-rs/2)_+,\quad 0<s<1 .
\]
The resulting marginal has total mean \(r\int Q=m\). We show that \(H_\mu(t)=\min(1,m/t)\) for almost every \(0<t<1\).

For an upper quantile \(Q\) put \(M_Q(p)=\sup\{t\ge0:H_\mu(t)>p\}\), with empty value zero. The reduced convolution formula of Blanchet, Lam, Liu and Wang~\cite[Proposition 2, (15)]{BLLW} gives, for an identical marginal with decreasing density and for almost every \(p\in(0,1)\),
\[
 M_Q(p)=\inf_{0<a<1/r}\frac{r}{1-ra}
             \int_a^{1-(r-1)a} Q(ps)\,ds .                        \tag{18}
\]
In the cited formula take quantile level \(1-p\) and trimming parameter \(ap\). Using a strict inverse changes at most the jumps of a monotone function. To include the atom at zero, first use \(Q_\delta(s)=Q(s)+\delta(1-s)\). The density is decreasing on its support by inversion. The two sums realized with the same uniform ranks differ by at most \(r\delta\) under every coupling. Conversely ranks for a law with atoms can be randomized in the corresponding quantile intervals. Thus the left side changes by at most \(r\delta\), as does the right side. Pass along a sequence \(\delta\downarrow0\).

For \(p\ge m\) the average inside (18), after division by \(1-ra\), is convex as a function of \(a\). Indeed it is the expectation of \(Q(p(a+(1-ra)V))\) for uniform \(V\). Its right derivative at zero is
\[
   r\int_0^1 Q(ps)\,ds-Q(0)-(r-1)Q(p)=m/p-m\ge0 .
\]
It follows that \(M_Q(p)=m/p\) there. Below \(m\) the capped inverse equals one by monotonicity when \(m<1\). For \(m=1\), take \(p\uparrow1\) in (18). The infimum at \(p=1\) is one by the derivative calculation, so the same lower bound holds for \(p<1\). Inverting gives the desired profile. Rounding the scalar variable upward to \(E_T\) preserves its successes at a cost tending to zero, as required for the supremum over finite laws.

\smallskip\noindent\emph{Necessity.}
Choose nearly maximizing scalar laws on \([0,1]\) in (4) and pass to a weakly convergent subsequence with limit \(\mu\). For every \(t\), the upper limit of their optimal strict probabilities is at most the largest probability of \(S\ge t\) for \(\mu\). Indeed one may pass to a weak limit of optimizing couplings along a subsequence at this \(t\), and the upper event with its boundary included is closed. The closed and strict optima agree except at countably many thresholds, by monotonicity and comparison with strict thresholds just below \(t\). Continuity of \(B\) and the reverse Fatou inequality give attainment in this enlarged class of scalar laws.

Suppose the bound \(J^*>0\) is attained. The mean \(m\) is a maximizer and lies in \((0,1]\). In fact \(m<1\), since the left derivative of \(J_B\) at one is \(-1/w\). Strict increase of \(B\) forces equality with the Markov profile almost everywhere in \((m,1)\). At each such threshold \(t\), a coupling maximizing the closed probability exists and has
\[
                 S=t\ \text{with probability }m/t,\qquad
                 S=0\ \text{otherwise}.
\]
This follows from equality in Markov's inequality. Every coordinate is bounded by \(t\), so sending \(t\) down to \(m\) bounds the common marginal by \(m\). For any \(t>m\) in this full measure set, each successful tuple contains at least two positive entries and every failed tuple has none. The mean number of positive entries depends only on the marginal. Sending \(t\) to the two ends gives
\[
                   2\le r\mu((0,1])\le rm .
\]
This proves (15). The sufficiency proof used no strict increase of \(B\).

\smallskip\noindent\emph{Two inputs.}
Put \(p_0=(2w-1)/(2w+1)\) and \(k=(1+p_0)/2=w(1-p_0)\). For any two-input scalar law and upper quantile \(Q\) one has
\[
                 M_Q(p)\le Q(x)+Q(y),\qquad x+y=p,
\]
at continuity points, by the union bound. There exist \(X,Y\) each uniform on \([0,k]\) with \(P=X+Y\) uniform on \([p_0,1]\). Choose vectors of lengths \(k,k\) whose sum has length \(1-p_0\), and take their inner products with a uniform point on the unit sphere in \(\R^3\). Add \(k\) to each inner product and halve. Each projection is uniform on the interval between its two extreme values. Integrating the union bound in this coupling gives
\[
 \int_0^1 H_\mu(t)\,dt
 =\int_0^1\min(1,M_Q(p))\,dp
 \le p_0+\frac{2(1-p_0)}{k}\int_0^k Q \le p_0+\frac2w\int_0^1 Q .
\]
For the reverse bound choose \(Q(s)=(k-s)_+\). For each \(p\), match the ranks \(s,p-s\) on \([0,p]\), completing on its complement. Their sum of prices is at least \(2k-p\) on this interval. Taking masses decreasing to \(p\) proves \(M_Q(p)\ge 2k-p\). The preceding integral bound is then equality, since \(2k-p_0=1\) and \(Q\) vanishes above \(k\). Round upward as before. This completes (17).
\end{proof}

\secx{7}{Small certificates and conditional information}{bounded}
Suppose there are \(n\ge r\) inputs. Say that \(Z\) has certificates of size \(r\) if, for each word \(x\), some at most \(r\) of its entries force \(Z\ge Z(x)\) under every completion. For a chain this is equivalent to the ability to certify each successful upper level with at most \(r\) records. The entries used may depend on the word. For a general order one must be able to force the whole principal upper set at \(Z(x)\).

\place{G}\startresult{Theorem G}
With certificates of size \(r\), the worst simultaneous shortfalls for \(n\) inputs are precisely \(R_{r,w}(B)\) and \(R^0_{r,w}(B)\). They are unchanged if one allows a general allocation with integral resource requirements of total size at most \(r\), subject to any polymatroid of capacities as defined below. For fixed finite data, a feasible common allocation can be constructed from a linear program. For nested events it suffices to retain just successful parts of given specialist plans to obtain the universal bound against those plans.
\end{statement}

\smallheading{Allocation model.}
Let \(I\) be a finite resource set and \(\rho\) a nondecreasing nonnegative submodular function with \(\rho(\varnothing)=0\). Each offered action \(a\) has an outcome \(z_a\) and uses a vector \(d_a\in\mathbb Z_{\ge0}^I\) with \(\sum_i d_{ai}\le r\). Choose a probability vector \(\xi\) on the finite list so that
\[
         l_i=\sum_a \xi_a d_{ai},\qquad
         \sum_{i\in U}l_i\le\rho(U)\quad(U\subseteq I).            \tag{19}
\]
Include an action using zero resources with an outcome below all others, adjoining a least point if necessary. The mass assigned to an action is continuously divisible. Integrality refers only to its resource vector. The constraints may couple the capacities of different resources.

\place{Gp}\begin{proof}
We first prove the bound for (19). For any finite weighted list as in (5), duality gives \(\beta\ge0,\ y_i\ge0\) such that
\[
 V(z_a)\le\beta+\sum_i d_{ai}y_i,\qquad
 \max_\xi \E_\xi V=\beta+\sum_i c_i y_i .                         \tag{20}
\]
Here sort the prices \(y_1\ge\cdots\ge y_k\), \(k=|I|\), and put \(c_i=\rho([i])-\rho([i-1])\). Indeed the dual assigns nonnegative multipliers to subset constraints, summing at each resource to its price. This is the greedy support calculation for a polymatroid~\cite{Edm}. The free constant for total mass is nonnegative because of the zero action. For fixed prices, the cheapest multipliers are \(y_i-y_{i+1}\) on the prefixes, \(y_{k+1}=0\). They cost \(\sum c_i y_i\). No smaller cost is possible since the vector \(c\) is feasible by diminishing returns and its value at \(y\) is this sum.

Make an inventory with mass \(c_i\) at price \(y_i\). Keep the top \(r\) units of this measure, padding with zeros if necessary, and normalize by \(r\). For each feasible plan draw an action, list its prices with multiplicities \(d_{ai}\), pad to \(r\) positions with zeros and permute uniformly. At every positive level the expected number of prices at or above it is bounded both by \(r\) and by the inventory above that level, by (19) on the corresponding prefix. Thus the law in any position is stochastically dominated by the normalized inventory. Lift the positions to that law, add \(\beta/r\) in each, multiply by \(w\), then cap each at one. We have obtained \(r\) copies of the same marginal, usable for every specialist, whose cost in (3) is at most (20). The same menu functions as in the proof of Theorem A dominate the specialists' payments. This proves both upper bounds.

For the certificate problem take one resource per marginal symbol, with its probability as capacity, and use the sum of capacities on any subset. For every word offer an action specifying its certifying symbols with outcome \(Z(x)\). A coupling induces an allocation by using these actions. In reverse, on the event of choosing an action enforce its named symbols. For each coordinate fill its unspecified slots by the normalized residual marginal, subtracting the masses already specified. If the unspecified mass is zero no filling is needed. This gives a coupling whose outcome dominates the action outcome. Give the zero action the added bottom and extend requests by zero there. Hence all the upper guarantees apply. Sharpness in both models follows by using \(r\) full inputs with all words offered and, if needed, appending constant inputs.

For a nested list of events take just the successful subplans offered by their specialists. Retain the full words in these subplans, or any certificates forcing the indicated events, as actions with the corresponding promised level. Each specialist of mass \(p_j\) is feasible for its own target with the remaining mass assigned to the bottom. Applying the result to this restricted list gives a common allocation paying at least \(B(p_j)-R^0_{r,1}(B)\) at every level. Fill the residuals as before. Thus one may recombine particular supplied witnesses without a new call to the underlying score optimization.

For a finite list of requests the common program uses (19) and one linear payment inequality per request, using the specialist values as data. For continuous piecewise linear \(B\) the whole utility class still gives finitely many tests. Partition the order polytope \(0\le f\le1\) of increasing functions according to which vertex plan maximizes its payment, and in which linearity interval the optimum lies. On each cell the shortfall for any fixed common plan is affine in \(f\), so it suffices to test its vertices. For general monotone \(B\) one can compute the optimal common shortfall to within \(1/T\) using only utilities rounded upward to \(E_T\). Indeed the rounded utility raises the specialist demand and raises the common payment by at most \(1/T\). This enumeration may be large. The claim concerns a finite construction when the required demand values are available.
\end{proof}

\smallheading{Observed states.}
Let a finite state be observed before allocation and prescribe the marginal laws or capacities conditionally on that state. If the plans may be chosen separately by state, the same additive bound for convex \(B\) holds even for state-dependent requests. Choose each common conditional plan before learning the requests. Average the conditional guarantees and apply Jensen to the specialist values. For any \(B\) the average of the conditional demands, less the same shortfall, is still guaranteed. This argument permits arbitrary state probabilities. Constraints tying decisions in different states can change the feasible set.

\secx{8}{A change of regime for real resource requirements}{divisible}
Keep (19), allowing real coefficients \(d_{ai}\) which are zero or at least one, with \(\sum_i d_{ai}\le r\). Denote the worst indicator shortfall by \(\widetilde R^0_{r,w}(B)\). The resource unit now plays a different role. With two distinct unit prices a success can use two different values. A single resource can instead be used in a continuously variable quantity.

\place{H}\startresult{Theorem H}
For continuous strictly increasing \(B\) with \(J^*>0\),
\[
 \widetilde R^0_{r,w}(B)\le J^*,\qquad
 \widetilde R^0_{r,w}(B)=J^*
     \quad\Longleftrightarrow\quad
 \text{some maximizer of \(J_B\) is at least \(1/r\)}.              \tag{21}
\]
For convex \(B\) the same conclusion holds for all increasing utilities. In particular the smallest integer bound on total use giving sharp additive regret \(1/e\) on a chain drops from six to three. If positive requirements may be arbitrarily small, one resource suffices to realize \(J^*\) for every \(r\ge1\).
\end{statement}

\place{Hp}\begin{proof}
For each mixture of indicators take the prices from (20). Multiply them and \(\beta\) by \(w\), writing \(b=w\beta,\ v_i=wy_i\). For an action set
\[
          S_a=b+\sum_i d_{ai}v_i,\qquad m=b+\sum_i c_i v_i,\qquad
          F(t)=\max_\xi \Prb_\xi(S_a>t).
\]
As in the proof of Theorem A the weighted specialist demand is at most \(\int_0^1 B(F(t))\,dt\), by applying (2) to the scalar \(S_a\). The common price is \(m/w\) and \(F(t)\le\min(1,m/t)\). This proves the upper bound.

The same profile obeys a constraint at every pair of suitably separated prices.
\[
          uF(u)+(t-ru)F(t)\le m \qquad (0<u<t/r).                 \tag{22}
\]
If \(b\ge u\), the constant alone pays \(u\), and any action with \(S_a>t\) uses remaining cost greater than \(t-u\). If \(b<u\), clip the unit prices at \(u-b\), keeping the constant unchanged. The clipped action cost now lies above or at \(u\) on \(\{S_a>u\}\) and is always at most \(b+r(u-b)\le ru\). The excess prices pay at least \(t-ru\) on \(\{S_a>t\}\). Both price vectors are nonnegative and ordered by the original ordering, so their support values use the same \(c_i\) in (20). They add to the original value. This proves (22) even though the two plans maximizing the probabilities may differ.

If the bound is sharp, take a sequence of instances and mixtures approaching it. Pass to a subsequence with \(m\) tending to a maximizer \(m_*\in(0,1)\). The nonnegative gaps between \(B(\min(1,m/t))\) and \(B(F(t))\) tend to zero in integral and along a further subsequence almost everywhere. By strict increase and continuity, \(F(t)\to\min(1,m_*/t)\) almost everywhere. If \(rm_*<1\), let \(u\) tend to \(m_*\) and \(t\) to one through these points in the limiting (22). This gives
\[
                  m_*+(1-rm_*)m_*\le m_*,
\]
a contradiction.

Conversely suppose \(rm_*\ge1\). Take one resource of capacity one and offer actions on each of \(w\) chains at levels \(t\in[m_*,1]\), with use \(t/m_*\), together with the common zero action. Use a finite grid containing both endpoints. The specialist can achieve \(m_*/t\) at each chain's level \(t\). Mix these level indicators uniformly by chain and with weights the increments in \(t\), beginning at zero. The mixed payment of any plan is at most \(m_*/w\), and the mixed demands approach the integral in (14) before its cost is subtracted. This proves (21). If there is no positive lower bound on use, take capacity \(m_*\) and requirements \(t\) instead. The argument for convex \(B\) is layer cake as before.
\end{proof}

\smallheading{Two levels revisited.}
The same argument determines the two-level region in this real model. In (12) replace the interpolated segment by \(\max(T,sU)\) on all of \([1,r]\), keeping slope \(U\) beyond \(r\). Indeed any cover of \(W\) as in (20) costs at least \(\max(pT,qU)\) and also at least \(p(T-rU)+qU\) if \(T>rU\), by the clipping proof of (22) with weak levels and \(w=1\). For \(q/p\le r\) take one resource of capacity \(q\) and actions consuming \(q/p\) and one, respectively, for the rare and broad outcomes. Price this resource at \(\max(Tp/q,U)\). For \(q/p>r\) use this example at ratio \(r\) and add a second resource of capacity \(q-rp\) with a broad action using one unit priced at \(U\). The value is bounded above by the displayed price costs in both constructions. This proves sharpness. The interpolation in (11) can therefore be strict for integral requirements.

\secx{9}{Finite optimization for continuously varying use}{realgrid}
The real model might appear to require a separate calculation for every resource system. We give a finite reduction of the same kind as in Sections 2 and 3. It applies also when (21) is strict. In particular all dependence on the original rank function disappears.

Fix \(T\ge1\), let \(M=rT^2\) and choose \(b\in E_T\). Place an inventory \(c_i\ge0\) at each price \(v_i=i/(rT)\), \(1\le i\le rT\), with \(\sum c_i\le r\). For each specialist allow a separate random vector \(D\) with
\[
       D_i\in\{0,1,1+1/T,\ldots,r\},\qquad
       \sum_i D_i\le r,\quad \E D_i\le c_i .                       \tag{23}
\]
The score \(Y=\min(1,b+\sum_i D_i v_i)\) belongs to \(E_M\). For any increasing function \(g\) on \(E_M\) put \(L(g)=\max \E g(Y)\) subject to (23). With probability weights \(\lambda_j\) use the budget \(\sum_j\lambda_j g_j(t)\le t+1/T\) on \(E_M\), restricting the outputs to \(E_T\). Maximize, in the sense of supremum, the expression
\[
            \sum_j\lambda_j B(L(g_j))-\frac{b+\sum_i c_i v_i}{w}   \tag{24}
\]
over all such inventories, bases and menus. Denote the value by \(\widetilde W_T\). For increasing indicators use the unrelaxed budget \(t\) and denote the value by \(\widetilde D_T\). Write \(\widetilde R\) for the real model with all increasing utilities.

\place{I}\startresult{Theorem I}
For every demand of Theorem A,
\[
 \begin{aligned}
  \widetilde W_T-1/(wT)&\le\widetilde R_{r,w}(B)
                                  \le\widetilde W_T+3/(wT),\\
  \widetilde D_T&\le\widetilde R^0_{r,w}(B)
                                  \le\widetilde D_T+3/(wT).
 \end{aligned}                                                    \tag{25}
\]
For a rational continuous piecewise linear \(B\) these are finite optimizations by linear programming. If \(B\) is also concave, \(\widetilde D_T\) can be computed in polynomial time in \(r,T\) and the bit length of the data.
\end{statement}

\place{Ip}\begin{proof}
Every grid problem yields an allocation problem. Use separate capacities \(c_i\), include one copy of each permitted vector on each of \(w\) chains and record \(Y\) there. Include a common zero action below them. A specialist can choose its designated chain on every draw, even at zero use. The common weighted payment is at most \((b+\sum c_i v_i+1/T)/w\), with the last increment omitted for indicators. This proves the lower bounds.

For the reverse direction take the dual (20) as in Section 8. Cap \(b,v_i\) at one, since every positive use is at least one. The capped score is unchanged. Retain the most expensive \(r\) units of inventory \(c\), keeping all of it if smaller. We explain how to realize each specialist against these same available amounts, with only separate capacity constraints.

Write its expected usage measure as \(\sum_i l_i\delta_{v_i}\). Its mass on any upper tail is at most that of the retained inventory by the prefix constraints and the total usage bound. Couple this measure upward to the top portion of the inventory of equal total mass, by sorting. At each occurrence of a positive requirement sample a destination from this coupling conditional on its current price. Move the \emph{entire} requirement there, merging amounts at equal destinations. This has the desired expected usages, never lowers the score and never produces a positive requirement less than one. Usage at price zero can be dropped after the move.

Round the unit prices upward to \(E_{rT}\) and merge equal levels. The cost increase before division by \(w\) is at most \(1/T\). The quantities still have to be discretized. Sort the prices in decreasing order, and for a realized vector \(d\) put \(s_j=T\sum_{i\le j}d_i\) in this order, with \(s_0=0\). For one uniform \(U\) in \([0,1)\) use
\[
        D_j=\frac{\lfloor s_j+U\rfloor-\lfloor s_{j-1}+U\rfloor}{T}.
\]
Every positive entry remains at least one, all individual means are preserved and the total is at most \(r\). Each partial sum differs from the old one by less than \(1/T\). By summation by parts the possible loss in the price sum is therefore at most \(1/T\), independently of the number of price levels. Round \(b\) upward to \(E_T\) and add one further grid step, capping at one. This costs at most \(2/T\) more and the new capped score dominates the old one in every realization.

Use the functions of Theorem A restricted to \(E_M\), rounding outputs up to \(E_T\) for general utilities. Indicator functions need no output rounding. All specialist demands increase weakly, and the cost increase is at most \(3/(wT)\). This proves (25).

For the finite assertion enumerate \(b\) and proceed as in Theorem B. In the indicator case the optimal threshold weights are uniform on \(1/M,\ldots,1\), by the argument for (4). For each threshold keep an independent unit flow through the successive prices. Its state records total use in units of \(1/T\) up to \(rT\) and capped score in units of \(1/M\) up to \(M\), starting at the given base. At each price the permitted increments are those of (23). The total flow-weighted increment at each price is constrained by the corresponding \(c_i\). Terminal flow at or above the threshold earns the specialist reward through \(B\). This gives polynomially many variables and constraints. As in Theorem C, concavity permits one linear program for each of \(T+1\) bases.
\end{proof}

\secx{10}{Arbitrary families of joint payoffs}{profiles}
The order in (1) can be removed. The argument uses a property of collections of payments on small subsets of the outcome space. This also allows continuous inputs, families of infinite linear dimension, and a different choice of certifying coordinates for each \emph{mixture} of payments.

Let \(n\ge r\) Polish spaces carry arbitrary prescribed probability laws. A family \(\mathcal F\) consists of upper semicontinuous functions \(f\) from their product to \([0,1]\). No ordering of inputs or outputs is specified. For each nonempty finite set \(D\) of words assume there is a probability law \(\tau_D\) on \(D\) such that
\[
           \max_{x\in D} f(x)\le w\int_D f\,d\tau_D
                               \quad(f\in\mathcal F).             \tag{26}
\]
These auxiliary laws need satisfy no marginal constraints. Equivalently, for every finite probability mixture \(V=\sum_j\lambda_j f_j\),
\[
      \sum_j\lambda_j\max_D f_j\ \le\ w\max_D V .
\]
This follows by separation on the simplex of \(D\) and compactness. In addition, for every such mixture and word \(x\) suppose some set of at most \(r\) coordinates of \(x\) forces \(V\ge V(x)\) on all completions. The latter condition is automatic for \(n=r\).

\place{J}\startresult{Theorem J}
For integer \(w\ge1\), the worst shortfall in (1) over all these families and all the prescribed laws is exactly \(R_{r,w}(B)\). For indicator families it is \(R^0_{r,w}(B)\). In particular Theorems A--C and F give the complete universal comparison in this model. One common coupling attains the asserted bound simultaneously, even for an infinite request family and discontinuous \(B\).
\end{statement}

\place{Jp}\begin{proof}
Every finite ordered example is covered. In each chain meeting \(D\), select a largest represented outcome and a word yielding it. Uniform probability on the selected words proves (26), and one can take \(n=r\). This gives sharpness.

For the converse the coupling family is weakly compact. Each payment is upper semicontinuous on it, so inequalities requiring lower bounds on payments are closed. For a finite list the downward closure of the attainable payment vectors is closed convex. Thus it suffices as in (5) to prove the bound for each mixture \(V\).

For every \(\epsilon>0\) we can cover \(V\) from above by a sum of finitely valued nonnegative marginal prices with total expected cost at most \(\max_\pi\E_\pi V+\epsilon\). To see this, partition each marginal space into cells of diameter at most \(1/l\) inside a compact set of mass at least \(1-1/l\), and one complementary cell. Use the supremum of \(V\) on each product cell as a finite payoff, keeping nonempty cells of zero probability as well. From an optimal finite coupling make a measure on representative words whose values are within \(1/l\) of the cell suprema. Its marginals converge weakly to the given ones, by comparison with points sampled inside the same cells. The measures are tight and any subsequential limit is feasible. Upper semicontinuity bounds the upper limit of the optimal values by \(\max_\pi \E_\pi V\). Finite duality and shifting the minima now give the proposed cover.

Write the price sum as \(b+\sum_i u_i\) with \(b\ge0\) and each \(u_i\) nonnegative of minimum zero. At a given word keep the coordinates certifying \(V(x)\) and use minimizing entries elsewhere. Thus \(V(x)\) is at most \(b\) plus the sum of the largest \(r\) realized prices \(u_i(x_i)\). Under any specialist law these \(r\) entries permuted uniformly have marginal dominated by the top \(r\) units of the sum of the marginal price distributions, normalized by \(r\). This is the counting argument of Theorem G. Lift them to that finite marginal, shift by \(b/r\), multiply by \(w\) and cap at one.

For \(t<1\) put \(g_j(t)=\sup\{f_j(x): w V(x)\le t\}\), with empty value zero, and put \(g_j(1)=\sup f_j\). Approximate all the suprema at a fixed \(t<1\) on a common finite subset of the sublevel. Condition (26) gives \(\sum_j\lambda_j g_j(t)\le t\) by passage to the limit. The scalar specialist comparison now follows from (3), with price error at most \(\epsilon\). The original specialist payments are dominated before applying \(B\), so no continuity of the demand is required. Send \(\epsilon\) to zero and use the finite intersection property. For indicators the functions \(g_j\) are themselves indicators or zero.
\end{proof}

\smallheading{Noncommuting observations.}
Suppose the observations give positive semidefinite matrices \(X(x)\) of order \(d\) in a bounded set, and allow any family of nonnegative functions \(F\) on their convex hull and its downward closure which are convex and increasing in the positive semidefinite order, with
\[
          F(tX)\ge t^\alpha F(X)\quad(0\le t\le1),\qquad
          \alpha\ge1 .
\]
Use \(f=F\circ X\) when bounded by one and upper semicontinuous. Then (26) holds with \(w=\lceil d^\alpha\rceil\). Use the determinant argument of optimal design~\cite{KW}. On the span of the ranges of the matrices from \(D\), choose a convex average \(M\) maximizing its determinant on this span. If the span is zero the conclusion is immediate. Otherwise the maximizing average is positive definite on that space. Differentiating \(\log\det\) towards each \(X(x)\) gives \(\tr(M^{-1}X(x))\le d\), hence \(X(x)\preceq dM\). The coefficients of this single average satisfy
\[
        \sum_{y\in D}\tau_D(y) F(X(y))\ge F(M)
                 \ge F(X(x)/d)\ge d^{-\alpha}F(X(x)).
\]
The matrix readout itself may be nonlinear in every input. Examples include arbitrary suprema of positive linear measurements raised to powers in \([1,\alpha]\), and sums of such functions, under the stated normalization. Already in order two, rank-one projectors in distinct directions can be pairwise incomparable. The functions \(X\mapsto(\tr(PX))^s\) for a continuum of exponents \(1<s<2\) have unbounded linear dimension, as is seen on \(X=tI\) for fixed rank-one \(P\). Neither phenomenon affects the bound. The sharpness in Theorem J is over families satisfying (26), without an assertion of equality for each matrix subclass.

\Needspace{16\baselineskip}\section*{Open question}\label{question}
\noindent\textit{What are the sharp additive regrets \(R_{r,1}(\mathrm{id})\) for three, four and five inputs in closed form?}

Theorem C gives converging upper and lower bounds. Theorem F shows that the first-moment profile misses every one of these values. In the two-input case the joint construction of two uniform ranks integrates a family of sharp union bounds. For more inputs one must optimize how the same price inventory can be split at all levels. The interpolation in Theorem D shows why even a pair of operating levels can distinguish discrete resource requirements from real ones.

\section*{Acknowledgments}
The author used ChatGPT for mathematical exploration, proof development, literature searches and preparation of this manuscript.

\end{document}